\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.08in]{geometry}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={A forward disk criterion for SRB measures with zero exponents allowed},pdfauthor={Xuyang Peng}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Pa}{\mathcal P}
\newcommand{\vol}{m_D}
\newcommand{\weak}{\rightharpoonup}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{leftmargin=*,label=\textup{(\roman*)}}
\title{A forward disk criterion for SRB measures\\with zero exponents allowed}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We characterize the compact invariant sets of a $C^2$ diffeomorphism that support an SRB measure, allowing zero Lyapunov exponents. On a $k$-disk we compare tangent volume growth over sliding blocks with the largest exterior growth in any dimension, adding a positive margin per missing direction in dimensions below $k$. An SRB measure exists exactly when, for some disk in the set and some margin, one can make the mean logarithmic discrepancy per iterate arbitrarily small by choosing the block length. We average over initial disk volume and take the upper time average at each fixed block length. Every subsequential limit of the corresponding Ces\`aro averages of pushed-forward disk volume is SRB with exactly $k$ positive exponents. We also obtain a pointwise criterion for empirical limits at almost every point of a disk. The proof bounds the volume inside a Bowen ball by refining the spatial scale backwards from blocks where a cone estimate fails. The logarithmic cost of the refinements is linear in the total length of those blocks.
\end{abstract}

\section{The criterion}

Let $f$ be a $C^2$ diffeomorphism of a smooth Riemannian manifold $M$ of dimension $d$ without boundary, and let $\Lambda\subset M$ be a compact invariant set. We use Young's definition \cite[Definition 2]{Young}. An \emph{SRB measure} on $\Lambda$ is an invariant Borel probability supported on $\Lambda$ with a positive largest Lyapunov exponent almost everywhere and absolutely continuous conditional measures on its unstable manifolds. Thus for every measurable partition whose atoms almost surely lie in unstable leaves and contain a relative neighborhood of the base point, the conditionals are absolutely continuous with respect to leaf volume. Their tangent spaces at regular points are the sums of \emph{all} positive Lyapunov spaces. The other exponents may include zeros.

Young \cite[\S 2]{Young} raised the general question of existence beyond Axiom A. We ask which attractors carry such a measure. There is a difficulty with tests based on typical points in the ambient manifold. For example, the product of a hyperbolic toral automorphism and the identity on a circle has an SRB measure on each fiber over the circle. Each of these measures has a basin of zero ambient volume. The relevant initial volume can be confined to a disk of smaller dimension. This raises two questions. How can we recognize a suitable disk without first finding the unstable manifolds of a measure? How can its forward images detect whether there are additional positive exponents transverse to the disk?

\subsection{The forward data}

Fix an integer $1\le k\le d$ and a number $\tau>0$. For a $k$-plane $E\subset T_xM$ and $N\ge1$ write
\begin{align}
 J_N(x,E)&=\Jac_k(D_xf^N|_E), \nonumber\\
 W_N(x)&=\max_{0\le q\le d}
       e^{\tau N(k-q)_+}\|\wedge^q D_xf^N\|, \label{eq:weight}\\
 b_N(x,E)&=\frac1N\log\frac{W_N(x)}{J_N(x,E)}. \nonumber
\end{align}
We use induced Riemannian volumes, $a_+=\max(a,0)$ and $\|\wedge^0 D_xf^N\|=1$. All logarithms are natural. The norm in dimension $q$ is the product of the $q$ largest singular values. In particular $b_N\ge0$. The advantage given to $q<k$ forces expansion even in the weakest tangent direction. Comparison with $q>k$ detects expansion missed by the disk.

A disk $D$ is the image of a closed $k$-ball by a $C^2$ embedding defined on a neighborhood of that ball. Write $\vol$ for induced volume and set
\[
 x_j=f^jx,\qquad E_j(x)=D_x f^j(T_xD),\qquad
 B_{N,n}(x)=\frac1n\sum_{j=0}^{n-1} b_N(x_j,E_j(x)).
\]
Here $N$ is the block length and $n$ counts starting times. For a Borel set $A\subset D$ of positive volume, let
\[
 \nu_A=\frac{\vol|_A}{\vol(A)},\qquad
 \mu_{n,A}=\frac1n\sum_{j=0}^{n-1}(f^j)_*\nu_A.
\]

\begin{theorem}\label{thm:main}
For fixed $k$ and $\tau$ the following conditions are equivalent.
\begin{enumerate}
\item\label{it:srb} There is an SRB measure on $\Lambda$ with exactly $k$ positive Lyapunov exponents, counted with multiplicity, each at least $\tau$ almost everywhere.
\item\label{it:strong} There is a $k$-disk $D\subset\Lambda$ such that
\begin{equation}\label{eq:strong}
 \inf_{N\ge1}\limsup_{n\to\infty}\int_D B_{N,n}\,d\nu_D=0 .
\end{equation}
\item\label{it:weak} There are a $k$-disk $D$, a Borel set $A\subset D\cap\Lambda$ with $\vol(A)>0$, and a sequence $n_i\to\infty$ such that
\begin{equation}\label{eq:weak}
 \inf_{N\ge1}\limsup_{i\to\infty}\int_A B_{N,n_i}\,d\nu_A=0 .
\end{equation}
\end{enumerate}
Under \ref{it:weak}, every weak limit along a subsequence of $\mu_{n_i,A}$ satisfies the description in \ref{it:srb}. In \ref{it:strong} this applies with $A=D$ and $n_i=i$. For any ergodic measure $\rho$ as in \ref{it:srb}, one can choose the disk in \ref{it:strong} so that $\mu_{n,D}\weak\rho$.
\end{theorem}

Consequently existence of an SRB measure is equivalent to \eqref{eq:strong} for \emph{some} $k,\tau,D$. Indeed an ergodic component can be chosen to be SRB, and its smallest positive exponent is constant almost everywhere. This answers the characterization question for arbitrary compact invariant sets, including attractors in the sense of \cite[\S 1]{Young}. The conditions are asymptotic. At each fixed $N$ they involve only finite forward orbits and derivatives, and \eqref{eq:weak} uses one sequence for all $N$.

\begin{corollary}\label{cor:point}
Fix a $k$-disk $D$. For $\vol$-almost every $x\in D\cap\Lambda$ the following holds for every sequence $n_i\to\infty$ and every $\tau>0$. If
\[
 \inf_{N\ge1}\limsup_{i\to\infty} B_{N,n_i}(x)=0,
\]
then every subsequential limit of $n_i^{-1}\sum_{j<n_i}\delta_{f^jx}$ is SRB with exactly $k$ positive exponents, each at least $\tau$ almost everywhere.
\end{corollary}

\subsection{Earlier criteria}

Several geometric criteria apply under hyperbolicity assumptions. Climenhaga, Dolgopyat and Pesin \cite[Theorem B]{CDP} use a positive-volume subset of a submanifold satisfying effective hyperbolicity and a tangency condition relative to measurable invariant cones. Dvorkin \cite[Theorem 3.1]{Dv} obtains an SRB ergodic component of every limit of averages starting on such a subset. Climenhaga, Luzzatto and Pesin \cite[Theorem A]{CLP} characterize existence on surfaces by recurrence to geometrically controlled hyperbolic sets. In arbitrary dimension Ben Ovadia \cite[\S 1.3]{BO} characterizes the existence of a hyperbolic SRB measure by positive leaf volume and returns to a Pesin set. Liu and Luo \cite[Theorem A and Remark 1.1]{LL} give a variational proof through a random analogue of this leaf condition.

Bai, Lin and Tian \cite[Corollary B]{Bai} give equivalent conditions for hyperbolic SRB measures with specified signs on an extendable continuous invariant splitting. Their Theorem A(1) with $a=0$ also allows zero exponents. It uses a fixed iterate $f^p$ with $\|Df^p|_E\|\le1$ everywhere on the attractor and an averaged expansion condition on a set of positive ambient volume. Their estimates use cones at selected times even in the absence of domination.

A second approach compares derivative growth and entropy. Burguet \cite{BurE} obtains an entropy lower bound for an empirical limit at almost every point for $C^\infty$ maps, with an SRB criterion at regular points. On surfaces he characterizes SRB existence for $C^\infty$ diffeomorphisms by positive upper expansion on a set of positive area \cite{BurS}. Crovisier, Yang and Zhang \cite[Theorems C and C$^\prime$, Corollary 1.5]{CYZ} prove an entropy formula along the strong unstable lamination in partial hyperbolicity, both for empirical limits at typical points and for every limit of Ces\`aro averages of volume on disks tangent to unstable cones. Their Appendix A, Theorems F and H, gives an entropy inequality and a volume estimate for disks tangent to a cone field under a dominated splitting. In a different application of exterior powers, Burguet, Liao and Tong \cite[\S\S 2.5--3]{BLT} group orbit segments and use Yomdin coverings to study continuity of exponents above an entropy threshold.

A closely related disk condition occurs in Ben Ovadia and Burguet \cite[Theorem A and Remark (5) following it]{BOB}. For $C^\infty$ diffeomorphisms they explain that expansion on a positive-volume part of a disk gives a criterion for a generalized $u$-Gibbs measure. The disks of disintegration may have dimension strictly smaller than the unstable dimension. Their Theorem C and Remark (2) give an ambient-volume characterization in the hyperbolic case. Crucially, Remark (2) after their Theorem 9.8 also gives an SRB measure allowing zero exponents. It assumes a set of positive ambient volume with expansion in their sense in dimension $k$ and with the $(k+1)$-st exponent nonpositive almost everywhere for every empirical limit of each point in that set. Their finite-regularity Theorem E uses an expansion threshold $3k^2R(f)/(r-1)$, where $R(f)$ measures maximal asymptotic derivative growth in both time directions.

We share the use of transported tangent planes and finite derivative blocks. In \cite{BOB}, Yomdin theory provides a positive density of times with controlled disk geometry, after which the construction works at lower regularity \cite[Remark (3) after Theorem E]{BOB}. Here one discrepancy on a disk controls both the geometry and the transverse exponents. We estimate the full orbit interval at $C^2$ regularity for any $\tau>0$, obtaining the SRB property for every limit along the sequence used in the test.

\subsection{Idea of the proof}

A small discrepancy has two local consequences. The least tangent expansion is large, and the derivative on the quotient by the tangent plane has much smaller norm. Thus a narrow cone about the moving plane contracts in slope. At the end of a run of such blocks we can project the image of a small orbit set injectively onto a $k$-plane and bound its volume.

An exceptional run may widen the cone by an arbitrarily large factor. We work backwards from the end of the orbit to determine how narrow the cone must be at earlier times. The same recursion that controls the slope specifies the spatial scales at which the linear estimates apply to pairs of points. Refining each piece relative to its preceding scale makes the logarithm of the number of pieces proportional to the total exceptional time. This gives a weighted local volume bound in Section~\ref{sec:volume}. Section~\ref{sec:entropy} converts it into an entropy estimate by the partition argument used in volume-growth proofs of the variational principle, as in \cite{BurS}. We then apply the Ledrappier--Young entropy formula. Section~\ref{sec:examples} shows that replacing the sliding blocks by a single long derivative changes the conclusion.

\section{Volume inside a small orbit set}\label{sec:volume}

Fix $D,k,\tau$. We abbreviate $J_n(x,T_xD)$ by $J_n^D(x)$. For a $C^\infty$ diffeomorphism and a $C^\infty$ disk on a closed manifold, Burguet's Reparametrization Lemma \cite[\S 3.3]{BurE} already gives
\[
 \int_Z J_n^D\,d\vol \le K_\gamma e^{\gamma n}
\]
for every $\gamma>0$ and $Z$ in a sufficiently small Bowen ball. Indeed, cover the disk by finitely many regular parameter cubes with derivative bounded by one. Take the growth threshold in that lemma below $-k\log^+\|Df^{-1}\|_\infty$, so that every point in the ball qualifies. Each cube then requires at most $e^{\gamma n}$ reparametrizations for large $n$, each with final image of bounded volume. This unweighted bound suffices for the entropy argument of Section~\ref{sec:entropy} in the smooth case.

At $C^2$ regularity we pay for local volume with the measured discrepancy. The key uniformity in the next lemma concerns $C$. The spatial scale and the prefactor can deteriorate freely as $N$ grows.

\begin{lemma}\label{lem:local}
There exists $C<\infty$ such that for every sufficiently large integer $N$ there are $\delta_N>0$ and $K_N<\infty$ with the following property. If $n\ge 2N$ and $Z\subset D\cap\Lambda$ is Borel with
\begin{equation}\label{eq:small}
 \diam f^j Z\le\delta_N\qquad(0\le j\le n),
\end{equation}
then
\begin{equation}\label{eq:local}
 \int_Z J_n^D(x)\exp\!\big(-Cn B_{N,n}(x)\big)\,d\vol(x)
 \ \le\ K_N\,2^{n/N}.
\end{equation}
\end{lemma}

\begin{proof}
Choose $L\ge 1+\tau$ with $\|D f^{\pm1}\|\le e^L$ on $\Lambda$. We use exponential coordinates of uniform small radius about points of $\Lambda$. All constants with a subscript $N$ may depend on $N$.

\subsection*{A block estimate for chords}
Consider a block of length $N$ starting at $x_j$. For this calculation write $E=E_j(x)$ and $E'=E_{j+N}(x)$. With respect to the orthogonal decompositions determined by these planes,
\[
 D_{x_j}f^N=\begin{pmatrix} U&V\\0&Q\end{pmatrix}.
\]
The lower right block represents the induced map on the quotient. Write $m(U)=\|U^{-1}\|^{-1}$ and $b=b_N(x_j,E)$. Then
\begin{equation}\label{eq:linear}
 m(U)\ge e^{(\tau-b)N},\qquad \|Q\|\le e^{bN}.
\end{equation}
Indeed, the $(k-1)$-st exterior norm is at least $|\det U|/m(U)$ by taking the first $k-1$ right singular vectors of $U$. Appending a unit vector of $E^\perp$ to an orthonormal basis of $E$ gives a $(k+1)$-volume equal to $|\det U|$ times the length of the vector's image under $Q$. Now use \eqref{eq:weight} and $J_N(x_j,E)=|\det U|$. When $k=1$ the first argument uses the empty product. When $k=d$ take $Q=0$.

Set $a_N=e^{-4LN}$ and $c=\tau/4$. Call the block \emph{good} if $b\le c$ and \emph{bad} otherwise. For another point $y\in Z$ and a depth $r\ge0$, suppose the chord
\[
 v=\exp_{x_j}^{-1}(y_j)=(u,w)\in E\oplus E^\perp
\]
satisfies
\begin{equation}\label{eq:cone}
 |v|\le\delta_N e^{-r},\qquad |w|\le a_N e^{-r}|u|.
\end{equation}
At the output, write $\exp_{x_{j+N}}^{-1}(y_{j+N})=(u',w')$. For fixed $N$, the coordinate expression of $f^N$ differs from its linear part by at most $H_N|v|^2$ on a sufficiently small uniform ball. By compactness this holds also when $M$ is noncompact. Since $|v|\le2|u|$, we may choose $\delta_N$ so that the error is at most $e^{-LN}a_N e^{-r}|u|$. Using $\|V\|\le e^{LN}$ and $m(U)\ge e^{-LN}$ gives
\[
 |u'|\ge \tfrac12 m(U)|u|,\qquad
 |w'|\le a_N e^{-r}(\|Q\|+e^{-LN})|u|.
\]
Consequently, for $x\ne y$ and all sufficiently large $N$,
\begin{equation}\label{eq:slope}
 \frac{|w'|}{|u'|}\le a_N e^{-r}\frac{2(\|Q\|+e^{-LN})}{m(U)}
 \le a_N e^{-r}\begin{cases}
 e^{-cN} & \text{on a good block},\\
 e^{4LN} & \text{on any block}.
 \end{cases}
\end{equation}
For the good case \eqref{eq:linear} bounds the middle factor by $4e^{-\tau N/2}$. The second bound uses only the uniform derivative and inverse bounds.

\subsection*{Backward choice of scales}
Fix an offset $0\le s<N$ and consider times $t_i=s+iN$ for $0\le i\le p=\lfloor(n-s)/N\rfloor$. First restrict to points of $Z$ with a fixed pattern of good and bad blocks at $t_0,\ldots,t_{p-1}$. Let $B$ be the number of bad blocks. Starting with $r_p=0$, put
\begin{equation}\label{eq:depth}
 r_i=\max(0,r_{i+1}+\ell_i),\qquad
 \ell_i=\begin{cases}4LN &\text{if block $i$ is bad},\\
                     -cN &\text{if block $i$ is good}.\end{cases}
\end{equation}
Since $-r_i+\ell_i\le-r_{i+1}$, the slope condition at $t_i$ propagates to $t_{i+1}$ by \eqref{eq:slope} as long as we impose the distance in \eqref{eq:cone} at each step.

In forward time the depth decreases by exactly $4LN$ on each bad block and never decreases on a good one. The final depth is zero. Therefore
\begin{equation}\label{eq:cost}
 r_0+\sum_{i=0}^{p-1}(r_{i+1}-r_i)_+=4LNB,\qquad
 \#\{i:r_i>0\}\le(1+4L/c)B .
\end{equation}
For the second estimate, each good block with $r_i>0$ increases the depth by exactly $cN$. Even for fixed $N$, the sum of the depths can grow quadratically in $B$.

\subsection*{Refining the pieces}
At time $s$ we partition the points of the pattern into at most
$K'_N e^{k r_0}$ Borel pieces satisfying \eqref{eq:cone} at depth $r_0$ for every ordered pair in a piece. To see this, parametrize the compact disk $f^sD$ by its original parameter ball. In exponential coordinates based at the first point, the normal component of a chord is bounded by a constant times the square of the parameter distance. The tangent component is bounded below by a positive constant times that distance for sufficiently close parameters, since the parametrization is an immersion. A grid of parameter cubes of side $\epsilon_N e^{-r_0}$ thus works for small $\epsilon_N>0$. We take the worst constants over the finitely many offsets.

At each time $t_i$, $1\le i\le p$, refine the current pieces to have image diameter at most $\delta_N e^{-r_i}$. For $r_i=0$ this is automatic by \eqref{eq:small}. Otherwise the preceding piece has image diameter at time $t_i$ at most
\[
 e^{2LN}\delta_N e^{-r_{i-1}}
\]
by the uniform Taylor estimate, reducing $\delta_N$ if needed. We can cover this image by at most
\begin{equation}\label{eq:refine}
 C_0\exp\!\big(d(2LN+(r_i-r_{i-1})_+)\big)
\end{equation}
sets of the required diameter. Indeed we may keep $e^{2LN}\delta_N$ within a fixed chart radius and use Euclidean cubes in uniformly bi-Lipschitz charts over $\Lambda$. The constant $C_0$ is independent of $N$. Disjointize the cover in a fixed order and pull the subdivision back to the initial set.

Thus \eqref{eq:cost} bounds the total number of pieces by
\begin{equation}\label{eq:pieces}
 K'_N \exp(C_1 NB)
\end{equation}
for a constant $C_1$ independent of $N$. In detail, the logarithmic cost after removing $K'_N$ is at most
\[
 k r_0 + (\log C_0+2dLN)(1+4L/c)B
        + d\sum_{i<p}(r_{i+1}-r_i)_+ .
\]
Using the preceding diameter in \eqref{eq:refine} is essential here. It charges only the increase of depth, even during a long succession of fine scales.

\subsection*{Projection at the last grid time}
On any resulting piece, the displacement between any two distinct image points at $t_p$ has slope at most $a_N$ relative to the transported plane at the first point. We show that a further bounded subdivision suffices to bound the integral of $J_{t_p}^D$ on each piece.

For each point and $k$-plane over $\Lambda$ choose a smooth coordinate projection $\pi$ to $\R^k$ whose derivative is isometric on that plane at that point. On a smaller, relatively compact neighborhood of the point-plane pair, $|D\pi(v)|\ge \beta |v|$ for vectors of sufficiently small slope relative to the indicated plane, with $\beta>0$. Take a finite cover of the compact Grassmann bundle by such neighborhoods. Choose $N$ large enough that $a_N$ fits every slope bound and $\delta_N$ small enough that the projections have Taylor error at most $\beta |v|/2$ on chords of length at most $\delta_N$, using the minimum $\beta$.

Subdivide by the first member of the cover containing the final point-plane pair. For a subpiece $Y$ the corresponding projection is injective on $f^{t_p}Y$ by the chord estimate and \eqref{eq:small}. Its Jacobian on the transported planes is at least $\beta^k$. The area formula on the Borel set $Y$ gives
\[
 \beta^k\int_Y J_{t_p}^D\,d\vol
 \le \int_Y\Jac_k(\pi\circ f^{t_p}|_D)\,d\vol
 =\operatorname{vol}_k(\pi(f^{t_p}Y)).
\]
The right side is uniformly bounded by the choice of charts. The remaining $n-t_p<N$ iterates cost at most $e^{dLN}$. Together with \eqref{eq:pieces}, this bounds the integral of $J_n^D$ on the whole pattern by $K''_N\exp(C_1 NB)$.

\subsection*{From the grid to sliding blocks}
For each point choose the offset with the fewest bad complete blocks, breaking ties by the smallest offset. This is a Borel choice. Each complete block start occurs once across all offsets. The number $B$ for the chosen offset satisfies
\[
 NB\le\#\{0\le j<n:b_N(x_j,E_j(x))>c\}
 \le c^{-1}n B_{N,n}(x).
\]
On a set of points with the same choice and pattern, the weight in \eqref{eq:local} with $C=C_1/c$ cancels the exponential cost. There are at most $N2^{n/N}$ choices of offset and pattern. Absorb $N$ into the prefactor to obtain \eqref{eq:local}.
\end{proof}

\section{Entropy of the limiting measures}\label{sec:entropy}

We allow the initial set to vary with the length of the orbit. This will give the pointwise statement as well as sufficiency in Theorem~\ref{thm:main}. On the compact Grassmann bundle $X=\Gr_k(TM|_\Lambda)$ put
\[
 F(x,E)=(fx,D_xf E),\qquad g(x,E)=\log J_1(x,E).
\]
Lift a measure $\nu_A$ on $D\cap\Lambda$ by the map $x\mapsto(x,T_xD)$ and denote the lift by $\widetilde\nu_A$. Write
\[
 \Gamma_{n,A}=\frac1n\sum_{j=0}^{n-1}(F^j)_*\widetilde\nu_A .
\]
This projects to $\mu_{n,A}$. The chain rule and the definition of the sliding average give
\begin{equation}\label{eq:lift}
 \int g\,d\Gamma_{n,A}=\frac1n\int\log J_n^D\,d\nu_A,\qquad
 \int b_N\,d\Gamma_{n,A}=\int B_{N,n}\,d\nu_A .
\end{equation}

\begin{proposition}\label{prop:limits}
Suppose $A_i\subset D\cap\Lambda$ are Borel sets of positive volume, $n_i\to\infty$ and
\begin{equation}\label{eq:subexp}
 \frac{\log\vol(A_i)}{n_i}\longrightarrow0,\qquad
 \Gamma_{n_i,A_i}\weak\Gamma .
\end{equation}
Let $\mu$ be the projection of $\Gamma$ to $\Lambda$. With $C$ as in Lemma~\ref{lem:local}, for every sufficiently large $N$ we have
\begin{equation}\label{eq:hbound}
 h_\mu(f)\ \ge\ \int g\,d\Gamma-C\int b_N\,d\Gamma-\frac{\log 2}{N}.
\end{equation}
If $\inf_{N\ge1}\int b_N\,d\Gamma=0$, then $\mu$ is SRB with exactly $k$ positive exponents, each at least $\tau$ almost everywhere.
\end{proposition}

\begin{proof}
The limit $\Gamma$ is invariant by telescoping, since the error tested against any continuous $\varphi$ is at most $2\|\varphi\|_\infty/n_i$. Thus $\mu$ is invariant as well.

\subsection*{From local volume to entropy}
Fix $N$ as in Lemma~\ref{lem:local}. Choose a finite Borel partition $\Pa$ of $\Lambda$ with diameter at most $\delta_N$ and $\mu$-null boundaries by disjointizing a finite cover by small balls with $\mu$-null boundaries. Put $\Pa^r=\bigvee_{j=0}^{r-1}f^{-j}\Pa$. For now write $n=n_i$, $A=A_i$, $\nu=\nu_A$, and let
\[
 R_n=J_n^D\exp(-CnB_{N,n}).
\]
For every atom $P$ of $\Pa^{n+1}$ with $p=\nu(P)>0$, the set $P\cap A$ satisfies \eqref{eq:small}. Jensen's inequality and \eqref{eq:local} give
\[
 \int_P\log R_n\,d\nu
 \le p\log\left(\frac1p\int_P R_n\,d\nu\right)
 \le p\log\frac{K_N 2^{n/N}}{\vol(A)}-p\log p .
\]
Summing and using \eqref{eq:lift} yields
\begin{equation}\label{eq:name}
 \frac1n H_\nu(\Pa^{n+1})\ge
 \int(g-Cb_N)\,d\Gamma_{n,A}-\frac{\log 2}{N}
 -\frac1n\log\frac{K_N}{\vol(A)}.
\end{equation}

We give the complementary entropy estimate since the initial distribution varies. Fix $a\ge1$ and split the first $n$ symbols into complete blocks of length $a$ starting at a given residue modulo $a$, together with at most two partial end blocks. Sum the subadditivity inequalities over the $a$ residues. Each complete starting position occurs once. Adding the missing nonnegative terms at the end and using concavity gives
\begin{align*}
 a H_\nu(\Pa^n)
 &\le \sum_{j=0}^{n-1} H_{(f^j)_*\nu}(\Pa^a)+2a^2\log|\Pa|\\
 &\le n H_{\mu_{n,A}}(\Pa^a)+2a^2\log|\Pa|.
\end{align*}
The last symbol of $\Pa^{n+1}$ costs at most $\log|\Pa|$. Each atom of $\Pa^a$ is a continuity set for $\mu$ by invariance. Hence
\[
 \limsup_{i\to\infty}\frac1{n_i} H_{\nu_{A_i}}(\Pa^{n_i+1})
 \le \frac1a H_\mu(\Pa^a).
\]
Letting $a\to\infty$ gives $h_\mu(f,\Pa)$ on the right. Now \eqref{eq:name}, continuity of $g,b_N$ and \eqref{eq:subexp} imply \eqref{eq:hbound}. The partition can depend on $N$ because the limiting measure stays fixed.

\subsection*{Recovering the entire positive spectrum}
Assume now $\inf_N\int b_N\,d\Gamma=0$. The functions $N b_N$ form a subadditive sequence over $F$. Indeed
\[
 W_{N+M}(x)\le W_N(x)W_M(f^Nx)
\]
by bounding each exterior power at both stages in the same dimension, while the tangent Jacobians multiply exactly. By invariance and the subadditive lemma for numbers,
\begin{equation}\label{eq:zero}
 \lim_{N\to\infty}\int b_N\,d\Gamma=\inf_{N\ge1}\int b_N\,d\Gamma=0 .
\end{equation}
In particular \eqref{eq:hbound} gives $h_\mu(f)\ge\int g\,d\Gamma$.

Write $\lambda_1(x)\ge\cdots\ge\lambda_d(x)$ for the Lyapunov exponents, with multiplicities, at a regular point of $\mu$. Put $S_q=\sum_{j=1}^q\lambda_j$, $S_0=0$, and $S_+=\max_q S_q$. The multiplicative ergodic theorem gives
\[
 \frac1N\log W_N(x)\longrightarrow
 G(x)=\max_{0\le q\le d}\{S_q(x)+\tau(k-q)_+\}.
\]
All normalized logarithms of exterior norms and tangent Jacobians are uniformly bounded on the compact base, by the bounds for $Df^{\pm1}$. Since
\[
 \int b_N\,d\Gamma=\frac1N\int\log W_N\,d\mu-\int g\,d\Gamma,\qquad
 \int g\,d\Gamma=\frac1N\int\log J_N\,d\Gamma
 \le\frac1N\int\log\|\wedge^k Df^N\|\,d\mu ,
\]
bounded convergence and \eqref{eq:zero} give
\[
 \int G\,d\mu=\int g\,d\Gamma\le\int S_k\,d\mu .
\]
Pointwise $G\ge S_+\ge S_k$, so equality holds almost everywhere throughout this chain of pointwise inequalities. From $S_k\ge S_{k-1}+\tau$ we get $\lambda_k\ge\tau$. From $S_+=S_k$ we get $\lambda_{k+1}\le0$ if $k<d$.

The Margulis--Ruelle inequality now gives
\[
 \int S_+\,d\mu=\int g\,d\Gamma\le h_\mu(f)\le\int S_+\,d\mu .
\]
By Ledrappier and Young \cite[Theorem A]{LY}, equality yields absolute continuity on the full unstable manifolds, even with zero exponents. Appendix~\ref{sec:ambient} explains the compact-support reduction for these results. This proves the proposition.
\end{proof}

\begin{proof}[Proof of sufficiency in Theorem~\ref{thm:main}]
Given \ref{it:weak}, pass to any subsequence on which $\mu_{n_i,A}$ converges and then to a further subsequence on which $\Gamma_{n_i,A}$ converges to some $\Gamma$. By \eqref{eq:lift} and continuity, for each $N$ we have
\[
 0\le\int b_N\,d\Gamma\le\limsup_{i\to\infty}\int_A B_{N,n_i}\,d\nu_A .
\]
Condition \eqref{eq:weak} and Proposition~\ref{prop:limits} give \ref{it:srb} for the chosen base limit. Clearly \ref{it:strong} implies \ref{it:weak}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:point}]
We adapt the Borel--Cantelli argument of \cite[\S 4]{BurE} to lifted empirical measures. Write $\gamma_n(x)=n^{-1}\sum_{j<n}\delta_{F^j(x,T_xD)}$. Choose a countable basis of convex open sets in the weak topology of probabilities on $X$ by using finitely many integral constraints from a countable dense family of continuous functions. For a basis element $U$ put
\[
 A(n,U)=\{x\in D\cap\Lambda:\gamma_n(x)\in U\}.
\]
For each positive rational $\epsilon$ the sum of $\vol(A(n,U))$ over those $n$ with $\vol(A(n,U))<e^{-\epsilon n}$ is finite. By Borel--Cantelli, outside a single null set, for every $U,\epsilon$ and all sufficiently large $n$,
\[
 \gamma_n(x)\in U\quad\Longrightarrow\quad \vol(A(n,U))\ge e^{-\epsilon n}.
\]

Fix such an $x$ and a limit $\Gamma$ of $\gamma_n(x)$ along a subsequence of the given sequence. Take convex basis neighborhoods $U_j$ of $\Gamma$ whose closures have diameters tending to zero in a compatible metric. Choose increasing indices along the subsequence with lengths $m_j$ so that $\gamma_{m_j}(x)\in U_j$ and $\vol(A(m_j,U_j))\ge e^{-m_j/j}$. The average of $\gamma_{m_j}$ over this set belongs to $\overline U_j$ by convexity. Hence \eqref{eq:subexp} holds for these lengths and sets. As in the preceding proof the pointwise hypothesis gives $\inf_N\int b_N\,d\Gamma=0$. Apply Proposition~\ref{prop:limits}. Every base limit has such a lift, and the exceptional set was chosen independently of $\tau$ and of the sequence.
\end{proof}

\section{Finding a disk from a measure}\label{sec:necessary}

\begin{proof}[Proof of necessity in Theorem~\ref{thm:main}]
Suppose \ref{it:srb} holds. Almost every ergodic component still satisfies the exponent conditions and gives full mass to $\Lambda$. The entropy formula also holds on almost every component by the ergodic decomposition of entropy and the Margulis--Ruelle inequality, since the nonnegative entropy deficit has integral zero. Thus we may choose an ergodic SRB measure $\rho$ as in \ref{it:srb}.

Let $E^u(x)$ be its measurable equivariant unstable plane. For $\rho$-almost every $x$,
\[
 \frac1N\log J_N(x,E^u(x))\longrightarrow S_k,\qquad
 \frac1N\log W_N(x)\longrightarrow S_k .
\]
Indeed $S_q+\tau(k-q)\le S_k$ for $q<k$, even when $\lambda_k=\tau$, and $S_q\le S_k$ for $q>k$. Thus $I_N=\int b_N(x,E^u(x))\,d\rho(x)\to0$ by bounded convergence.

There is a common full $\rho$-measure set $R\subset\Lambda$ of regular points generic for $\rho$ on which the plane field is equivariant and
\[
 \frac1n\sum_{j<n}b_N(f^jx,E^u(f^jx))\longrightarrow I_N
 \qquad\text{for every }N\ge1 .
\]
This follows from Birkhoff's theorem for countably many functions. We need $R$ to have full volume on an entire disk. For this we use the strict positivity of the conditional densities on a subordinate partition from \cite[\S 3.1 and Corollary 6.1.4]{LY}. Choose a typical atom on which $R$ has full conditional measure, hence full leaf volume. It contains an open neighborhood of its center in the immersed $C^2$ unstable manifold \cite[\S\S 1.2, 1.4]{LY}. Take a small compact embedded disk $D$ inside that neighborhood. Since $\Lambda$ is closed and $\vol(D\setminus R)=0$, we have $D\subset\Lambda$.

At points of $R$ on this disk its tangent is $E^u(x)$. Indeed unstable leaves through points of the same leaf agree, by exponential backward convergence, with their local smooth structures given by the unstable manifold theorem. Thus for $\vol$-almost every $x\in D$, $B_{N,n}(x)\to I_N$ for each $N$. Bounded convergence on the disk gives \eqref{eq:strong}. Genericity on the same full-volume set gives $\mu_{n,D}\weak\rho$.
\end{proof}

\section{What the blocks detect}\label{sec:examples}

\subsection*{A neutral transverse direction}
For the example in the introduction take
\[
 f(z,t)=(Az,t)\quad\text{on }\T^2\times\T^1,\qquad
 A=\begin{pmatrix}2&1\\1&1\end{pmatrix}.
\]
With the flat metric the singular values of $Df^N$ are $\lambda^N,1,\lambda^{-N}$, where $\lambda>1$ is the larger eigenvalue of $A$. On any short unstable segment in a fiber, $k=1$ and $J_N^D=W_N=\lambda^N$ for $0<\tau\le\log\lambda$. Thus all the discrepancies vanish, including at the endpoint $\tau=\log\lambda$. The invariant probability given by Haar measure on that fiber is SRB. Any point in its basin must have that same circle coordinate. This illustrates the role of disk volume, as in \cite[Remark (6) after Theorem A]{BOB}.

\subsection*{One long block can miss the obstruction}
The comparison in \eqref{eq:weight} might suggest measuring just $b_n(x,T_xD)$ along the entire orbit segment. A recent example of Cao, Mi, Zang and Zou \cite{CMZZ} shows why this simplification fails, even with the comparison in every exterior degree.

\begin{proposition}\label{prop:one}
There is a $C^\infty$ diffeomorphism of a closed manifold with no SRB measure for which some smooth disk $D$, some $\tau>0$ and some Borel set $A\subset D$ of positive disk volume satisfy
\[
 b_n(x,T_xD)\longrightarrow0\quad(x\in A),\qquad
 \int_A b_n(x,T_xD)\,d\nu_A\longrightarrow0 .
\]
\end{proposition}

\begin{proof}
Use the diffeomorphism of $\T^2\times S^2$ in \cite[Theorem A]{CMZZ}. It has no SRB measure and has a continuous invariant splitting $E^s\oplus E^{cu}$ with a uniformly contracting line $E^s$ and a three-dimensional bundle $E^{cu}$ such that
\[
 \liminf_{n\to\infty}\frac1n\log m(D_xf^n|_{E^{cu}(x)})>0
\]
at almost every point for ambient volume. Choose $\tau>0$ so the lower limit exceeds $2\tau$ on a set of positive volume. Foliating a small coordinate box by parallel three-disks transverse to $E^s$ and applying Fubini gives a compact such disk $D$ meeting the set in a Borel subset $A$ of positive disk volume.

Make the two bundles orthogonal using a uniformly equivalent continuous metric. This changes the normalized logarithms by $O(1/n)$, since the comparisons of volume at the two endpoints are uniform. For $x\in A$ and all sufficiently large $n$ depending on $x$, every singular value on $E^{cu}(x)$ exceeds $e^{\tau n}$, and the remaining singular value is less than one. Hence with $k=3$ the maximum defining $W_n$ in this metric is precisely $\Jac_3(D_x f^n|_{E^{cu}(x)})$. The projection of $T_xD$ onto $E^{cu}(x)$ along $E^s(x)$ has Jacobian bounded below by a fixed $a>0$ on $D$. By invariance, projecting the image back onto $E^{cu}(f^nx)$ shows that $J_n^D(x)\ge a W_n(x)$ in this metric. This proves the pointwise limit. Uniform bounds for $Df^{\pm1}$ give the integral limit.
\end{proof}

\appendix
\section{Compactly supported measures on a noncompact manifold}\label{sec:ambient}

We detail why the compact-manifold results used above apply to an invariant probability supported on $\Lambda$. The derivative cocycle already has bounded logarithms of the norms of both the derivative and its inverse there. For the smooth dynamical statements we realize the map near $\Lambda$ in a closed manifold with one additional zero exponent.

Form the mapping torus with $(x,t+1)\sim(fx,t)$ and let $\iota(x)=[x,0]$. Its flow boxes have $C^2$ changes of coordinates preserving the vertical vector field. Multiply that field by a compactly supported $C^2$ function equal to one near the compact suspension of $\Lambda$. In each box the transverse coordinate stays fixed and the vertical coordinate solves a scalar $C^2$ differential equation. Thus the time-one map is $C^2$ in this atlas, by composing the local flow maps with the $C^2$ changes of charts. Use a compatible smooth structure \cite[Theorem 2.2.17]{Lawson} and enclose the support in the interior of a compact smooth domain, obtained by a regular level of a smooth cutoff. Double the domain, extending the map by the identity on the second copy. This gives a $C^2$ diffeomorphism $\widehat f$ of a closed manifold.

In section coordinates near $\iota(\Lambda)$ the map is $(x,t)\mapsto(fx,t)$, and the inverse has the analogous form. Thus transport by $\iota$ preserves metric entropy and adds a trivial one-dimensional summand to the derivative cocycle. In particular the Margulis--Ruelle bound transfers unchanged. At a regular point of the section, sufficiently small local unstable plaques lie in the section. Indeed their backward orbits stay close to the center's backward orbit and converge exponentially, while the vertical coordinate stays constant. Conversely the local unstable disks for $f$ in the section have this same property. Equivalently, the local unstable manifold theorem in the product charts gives the same germs, with equivalent induced leaf volumes.

For completeness we explain the passage to arbitrary subordinate partitions. Take a relatively compact open neighborhood $U$ of $\Lambda$ on which the section formulas hold in both directions and put
\[
 R_U=\{y\in U:f^{-j}y\in U\text{ for all }j\ge0\}.
\]
At almost every center $x$ the set $R_U$ contains a neighborhood of $x$ in its unstable leaf by local backward contraction. For points of $R_U$, the section map identifies the full backward orbits. It therefore identifies $W^u(x)\cap R_U$ with $W^u(\iota x)\cap\iota(R_U)$ by exponential backward convergence. On these pieces the leaf volume classes agree. Indeed, a global unstable leaf is the countable union of forward iterates of local plaques along the backward orbit, which can be chosen inside $U$ with all backward iterates in $U$. For each finite forward segment ending in $R_U$ and starting on such a plaque, the section formulas hold on a neighborhood of the segment in the section. The identification on that part of the iterated plaque is consequently smooth of class $C^2$ in both directions.

Restrict any subordinate partition on either side to the corresponding full-measure set $R_U$ or $\iota(R_U)$, transfer it by the section map, and take singletons elsewhere. The resulting measurable partition is subordinate almost everywhere because it retains leaf neighborhoods at typical centers. Restriction to a full-measure set preserves the conditional probabilities there. This proves equivalence of the absolute continuity assertions. The strictly positive densities needed in Section~\ref{sec:necessary} can likewise be used on a small section disk in the compact model.

\end{document}